\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Perf}{\operatorname{Perf}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Fuk}{\operatorname{Fuk}}

\newcommand{\Dsg}{\mathrm D_{\rm sg}}

\newcommand{\C}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\Cl}{\operatorname{Cl}}

\hypersetup{pdftitle={Four-planes and prime powers in Grassmannian mirror symmetry},pdfauthor={Christopher D. Long}}
\title{Four-planes and prime powers in\\ Grassmannian mirror symmetry}
\author{Christopher D. Long}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every critical point of the Grassmannian mirror for four-planes in odd ambient dimension lies in a plabic chart. The Galois automorphism of squaring isolates the singular minors of a rectangle chart. A short list of replacements then handles all periods, including configurations containing a triangle. In arbitrary rank $k$ and ambient dimension $p^a$ with $p$ prime and $k<p$, one chart contains all critical points. We also prove that the sum and product distinguish the spectral points whenever $k$ is less than twice the least prime divisor of the ambient dimension. A signed chart calculation and local generation give fibrewise split-closed monotone homological mirror symmetry in both families. Two extremal spectral points fix the ambiguity in the Seidel convention and identify the field supported by each chart object.
\end{abstract}

\section{Results}
Let $1\le k<n$, $D=k(n-k)$ and $X=\Gr(k,n)$. We use $q=1$ and complex coefficients. In the Marsh--Rietsch mirror $(Y,W)$, the critical points are Fourier planes, indexed by
\[
 I\subset\{u:u^n=(-1)^{k-1}\},\quad |I|=k,\qquad
 w_I=n s(I),\qquad s(I)=\sum_{u\in I}u,\quad b(I)=\prod_{u\in I}u .
\]
The column with index $i$ is $(u^i)_{u\in I}$ for $0\le i<n$. We can divide all roots by a common fixed phase for all minor tests and for testing equality of sums and products. Thus for these tests we work with $n$th roots of unity. See \cite[Corollary 3.12]{Karp}, \cite[Proposition 9.2]{MR} and \cite{Rect,Plabic} for the critical scheme and conventions.

\begin{theorem}\label{coverage}
Every such plane belongs to a top-cell plabic chart in the following cases.
\begin{enumerate}
\item $k=4$ and $n$ odd.
\item $n=p^a$ for a prime $p$, $a\ge1$ and $k<p$. Here the same chart works for all planes.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{application}
With the signed chart result of \cite[Proposition 4]{Plabic}, in either family of Theorem~\ref{coverage} and for every $w$ there are equivalences
\begin{equation}\label{equiv}
 D^\pi\Fuk_w(X)\simeq
 \Perf_{\ZZ/2}(\Cl_D)^{\oplus m_w}\simeq
 \Dsg(W^{-1}(w))^\pi,\qquad m_w=\#\{I:w_I=w\}.
\end{equation}
The Fukaya summands are split-generated by objects on monotone tori. The critical system labelled by $I$ on any of the indicated chart tori has support exactly the quantum field $I$. The equivalences may be chosen to match that factor with the local singularity category at $I$. The same conclusions hold upon replacing $k$ by $n-k$.
\end{theorem}

Here we use oriented spin branes in the monotone category with zero background class, parity grading, rank-one complex systems and line area one as in \cite{She,Plabic}. Superscript $\pi$ indicates split closure, $\Cl_D$ is the complex Clifford algebra on $D$ odd generators for a nonsingular form, and $\Dsg$ denotes the bounded coherent derived category modulo perfect complexes. In both families with $2\le k\le n-2$, $D$ is even, so each factor is the category of two-periodic perfect complexes over $\C$. The equivalence concerns the Fukaya category of $X$ and the singularity categories of its mirror. No family transform or opposite Fukaya--Seidel direction is asserted.

Castronovo proved the prime ambient case \cite[Theorem 4.9]{Rect} and studied tori from plabic graphs in \cite{Cas}. Castronovo, Gorsky, Simental and Speyer proved the odd two-plane case and formulated the coprime torus generation conjecture \cite[Conjecture 1.4]{CGSS}. Theorem~\ref{application} gives its four-plane case and a family of unbounded ranks. For terminal central fibres Galkin and Mikhalkin \cite[Section 4, Theorem 1 and Remark 4.3]{GM} obtain the vertex potential with counts modulo two. The complex-coefficient application here uses the signed disk calculation of \cite{Signed,Plabic}, the Grassmannian lattice calculation and the common circle in \cite[Proposition 4]{Plabic}. Section~\ref{details} supplies details of this input, including the equivariant construction. The chart coverage and arithmetic arguments below are independent of it.

Tang's deep-locus theorem \cite{Tang}, applied to the presentation in \cite[Corollary 4.44]{CGSS}, gives coverage by general cluster charts in the coprime case. Here the charts are plabic, and for prime powers in the specified range one chart works simultaneously. The Fourier nonvanishing criterion we use is a special case of \cite[Theorem 4]{OSW}. The construction in Section~3 arranges it on an entire maximal weakly separated collection.

\section{Separation and generation}
Cotti \cite[Theorem 4.4]{Cotti} gives the sharp range for separation by the sum alone. We include a short proof of the direction we need and adjoin the product to treat repeated values.
\begin{proposition}\label{separation}
Let $p$ be the least prime divisor of $n$. If $k<2p$, the pair $(s,b)$ is injective on the spectral subsets. If $k<p$, the sum alone is injective.
\end{proposition}
\begin{proof}
After the common rescaling, equality of sums gives equality of power sums in degrees $1,\ldots,p-1$ by applying $\zeta_n\mapsto\zeta_n^i$ for $1\le i<p$. Newton's identities give the elementary coefficients in these degrees. For unit roots $e_{k-j}=b\overline{e_j}$. The two ranges cover all coefficients if $k<2p$. When $k<p$ the first range already suffices.
\end{proof}

For instance the two distinct subsets of twelfth roots with exponent sets $\{0,1,4,7,10\}$ and $\{0,2,3,8,9\}$ each have sum one and product $\zeta_{12}^{10}$. Hence even in the coprime case a uniform argument for larger ranks will need more than this pair of invariants.

\begin{proof}[Proof of Theorem~\ref{application} from Theorem~\ref{coverage}]
For $2\le k\le n-2$ use \cite[Sections 2--5]{Plabic}. We recall the steps to specify where we use the prior results. The small quantum ring is a product of fields indexed by $I$ and its $w$-summand has dimension $m_w$. Each critical point is Morse, so the singularity category has the right-hand description in \eqref{equiv} by the local Clifford calculation and splitting over the singular points.

Choose one chart per point. The signed chart proposition realizes the restriction of $W$ as the potential of a monotone spin torus. At the critical holonomy the self-Floer cohomology has the parity dimensions of torus cohomology by the derivation argument of \cite[Section 5]{Plabic}. Write $f$ for the unital length-zero closed--open map of the brane, and define its support by $f(e_J)\ne0$ for the primitive quantum projectors $e_J$. Since $f(c_1(TX))=w_I\,1$ and the unit is nonzero, the support is nonempty and confined to curvature $w_I$ \cite[Section 1.2]{Ton}. If $k<p$ for the least prime divisor $p$ of $n$, the value already identifies the field by Proposition~\ref{separation}. We give the argument for repeated values as well.

\paragraph{Determining the label.}
Use the first coordinate circle on $\Gr(n-k,n)$, transported by annihilator duality. Choose the direction for which the maximal fixed component consists of the planes containing the first coordinate line. At a fixed plane $V$ there, the normal representation is the space of maps from that line to $\C^n/V$. This gives $k$ weights of absolute value one. The dual locus consists of $k$-planes annihilated by evaluation on that line. It is the transverse zero locus of this section of the dual tautological bundle $U^*$, so its class is $c_k(U^*)$. Indeed at a zero the variation of the plane can prescribe independently the evaluation on each basis vector. The formula of McDuff--Tolman \cite[Theorem 1.9(i)]{MT} gives this leading class for the Seidel element after Poincar\'e duality and specialization of the grading and area monomials to one. We specialize the finite expression here, without evaluating arbitrary Novikov series. A correction of sphere class $A$ would have cohomological degree $2k-2c_1(A)<0$ since positive classes have $c_1(A)\ge n$. Reversing the loop inverts the Seidel element. On the field $J$, $c_k(U^*)$ evaluates as $b(J)$ in the spectral convention of \cite[Section 2]{Plabic}.

We distinguish the point loop rotating column one positively from the convention used to define the Seidel representation. On the chart torus the positive point loop translates along the negative of the frozen first-row basis vector in the point convention of \cite[Proposition 4]{Plabic}. The frozen quotient shifts the initial consecutive interval by one, so its value is $b(I)$. The Lie frame is transported to itself. Tonkonog \cite[Theorem 1.7(a) and Remark 1.8]{Ton} therefore gives the scalar $b(I)^{-1}$ for the orbit convention of \cite[Section 5]{Plabic}, inverted for the reverse convention. By multiplicativity of the length-zero action, on any supported field $J$ we have
\[
 s(J)=s(I),\qquad b(J)=C\,b(I)^\delta,\qquad \delta\in\{1,-1\}.
\]
Here we even allow a fixed scalar normalization $C\ne0$. We only require $C$ and $\delta$ to be fixed as the local system varies on one chart. Indeed the two formulas compare the same Hamiltonian circle up to reversal. Its class or its inverse has scalar action by the corresponding orbit character, and the spin sign is fixed independently of holonomy. To see the constraint on $J$, multiply this scalar action by the nonzero image of the projector of $J$.

We can determine them intrinsically. Put $\zeta=\exp(2\pi\mathrm i/n)$ and
\[
 I_0=\{\exp((2j-k+1)\pi\mathrm i/n):0\le j<k\}.
\]
These are exactly the $k$ roots with greatest real part, with a strict gap to the remaining roots. Thus the real part of the sum is uniquely maximized by $I_0$. Its value determines it, and likewise the value of $\zeta I_0$ determines that set by rotation. Both points lie in \emph{every} plabic chart. In fact for any $k$ distinct column indices $j_t$ their minor is a nonzero column rescaling of the Vandermonde determinant on $\zeta^{j_t}$, since the row roots form a consecutive progression. Thus we can use both calibrations on the very torus being tested, independently of the coverage argument. Their products are $1$ and $\zeta^k$. Applying the supported-field equation first gives $C=1$, then $\zeta^k=\zeta^{k\delta}$. In these families $(k,n)=1$ and $n>2$, so $\delta=1$. Thus the element whose orbit action in the positive point convention is $b(I)^{-1}$ acts as $c_k(U^*)^{-1}$ on these systems. This comparison is invariant under simultaneous reversal. For four-planes the least prime divisor is at least three, so $4<2p$. Proposition~\ref{separation} now gives $J=I$ in every case.

Thus the chosen objects have singleton supports exhausting the fields. For a direct generation argument use Smith \cite[Remark 1.5, Theorem C and Theorem 3.6]{JS}. Each isolated torus critical point split-generates its own local quantum summand, identified above, and yields the category of matrix factorizations over the completed local ring of its potential. The open chart identifies that germ with the corresponding mirror germ. Different quantum summands are orthogonal and exhaust the fixed-curvature category. The formal Morse lemma, Orlov's completion theorem \cite[Theorem 2.10]{Orl} and the quadratic calculation \cite[Sections 4--5]{Dyc} give \eqref{equiv}. Equivalently the product of the length-zero actions is injective on the curvature summand and hence so is the full closed--open map, as required by \cite[Corollary 2.18]{She}. This fixes the matching of summands without specifying a preferred functor within a summand.

For $k=1$ use the projective Clifford torus with potential $x_1+\cdots+x_{n-1}+(x_1\cdots x_{n-1})^{-1}$ from the toric disk formula \cite{CO}. Its critical systems have all $x_i$ equal to the same $n$th root and have distinct values. The same support argument applies. Annihilator duality is a Pl\"ucker isometry. On spectral sets taking the complement and negating the roots gives the dual indexing and preserves $w$, since the sum of the entire root set is zero. To check the field labels, let $Q$ be the quotient bundle on $\Gr(k,n)$. The dual tautological bundle on the other Grassmannian pulls back to $Q$. For $j\le n-k$, the coefficients of $c(Q)=1/c(U)$ evaluate by the ordinary Chern relations since the degrees are below $2n$. On the field $I$, the reciprocal of $\prod_{u\in I}(1-u t)$ agrees through this range with $\prod_{v\notin I}(1-vt)$, taking complements in the spectral root set. This gives the claimed negated complement on fields as well.
\end{proof}

\section{One chart in arbitrary rank}
Use zero-based column labels. Two $k$-sets are weakly separated if the word of their symmetric difference, recording the set of origin in increasing order, changes letter at most twice. A weakly separated collection of $k(n-k)+1$ distinct labels is a top-cell plabic collection by \cite[Theorem 1.6]{OPS}. Its nonvanishing locus is a chart as in \cite[Section 4]{Plabic}. We include all $n$ cyclic intervals. These are automatically compatible and their minors are Vandermonde determinants up to nonzero factors.

Write $[a,b)$ for the integers from $a$ to $b-1$. The remaining rectangle labels are
\[
 [0,c)\cup[j+c,j+k),\qquad 1\le c<k,\quad 1\le j<n-k.
\]
\begin{lemma}\label{repeat}
For every $d\mid n$ with $d>k$ there is a plabic collection in which every label has distinct residues modulo $d$. Besides cyclic intervals, its reductions consist of rectangle labels for $d$ and subsets of $k+1$ cyclically consecutive positions with one omitted.
\end{lemma}
\begin{proof}
For each $h=d,2d,\ldots,n-d$, remove all rectangle columns $h-k+1\le j\le h-1$. Insert instead
\begin{equation}\label{patch}
 [0,c)\ \cup\ [h-a,h)\ \cup\ [h+c+\epsilon,h+c+\epsilon+b),
 \qquad a+b+c=k,
\end{equation}
where $a,b\ge1$, $c\ge0$, and $\epsilon\in\{0,1\}$ with $\epsilon=1$ required if $c=0$. The count is $(k-1)+2\sum_{c=1}^{k-2}(k-c-1)=(k-1)^2$. The prefix ends strictly before the left block and the two blocks have a positive gap. Within a replacement we recover $c,a,\epsilon$ from the three runs, allowing an empty prefix. Distinct replacements have different left-block endpoints. These labels are distinct from the retained labels and the cyclic intervals. Reduction modulo $d$ makes the three runs consecutive with at most one omission. Retained columns have $j\bmod d$ in $[0,d-k]$, giving the other stated reductions.

Here are details of compatibility. Call the part after the initial prefix the tail. Within one replacement order two labels by decreasing $c$, breaking ties by decreasing $\epsilon$. Write $+$ for the first label. The prefix difference is positive if present. The left intervals are nested, and the right interval of the first starts weakly later. Thus the left difference has one sign and the right difference has order $-,+$ with either sign possibly absent. There are at most two changes.

Order the different replacements and retained rectangle columns by their original positions. For two labels in different positions the earlier tail ends weakly earlier. The later tail, once it starts, has no gap up to that earlier endpoint. Indeed a rectangle just before $h$ ends at most at $h-1$, and a replacement at $h$ ends at most at $h+k-1$, before the next multiple of $d$. Thus the tail differences occur in order $+,-$. Accounting for prefixes can only delete initial tail entries and prepend a difference of one sign, since both prefixes start at zero. The same argument works for two rectangles at one $j$ with equal endpoints. This proves weak separation and the count gives the claim.
\end{proof}

In particular, if a Fourier plane of projective period $d>k$ is in the rectangle chart at $d$, it lifts to a chart at every multiple of $d$. Indeed the extra minors in Lemma~\ref{repeat} are Vandermonde multiples of elementary coefficients by the characteristic polynomial relation. For omission of index $i$ in $[0,k]$ the multiplier is $e_{k-i}$ up to sign. These minors themselves are rectangle or cyclic labels at $d$ after translation.

\begin{proof}[Proof of Theorem~\ref{coverage} for prime powers]
Take $d=p$ in Lemma~\ref{repeat}. For completeness we give the special case of the universal sampling principle \cite[Theorem 4]{OSW} used here. For a label $j_1<\cdots<j_k$ divide $\det(z_i^{j_t})$ by the ordinary Vandermonde. The quotient is an integral polynomial by alternation. Its value at all ones is
\[
 \det\bigl(\tbinom{j_t}{i-1}\bigr)_{i,t=1}^k
 =\prod_{r<t}\frac{j_t-j_r}{t-r},
\]
by expanding at one and comparing the lowest alternating term. This is a unit modulo $p$. In $\ZZ[\zeta_{p^a}]/(1-\zeta_{p^a})=\mathbb F_p$ all the roots reduce to one, so the quotient is nonzero at every Fourier subset. The Vandermonde itself is nonzero over $\C$. Thus one chart works simultaneously for all subsets.
\end{proof}

\section{The odd four-plane calculation}
Normalize the four distinct roots to $x_1,\ldots,x_4$ with $x_1=1$. Write $d$ for the order of the group they generate. It is odd, divides $n$ and is at least five. Write $v_t=(x_i^t)_i$ and $[a,b,c,e]=\det(v_a,v_b,v_c,v_e)$. Translation of all exponents preserves vanishing, as does reflection by complex conjugation. In a primitive block let $3\le r\le d-3$. The three rectangle tests at $j=r-2$ are
\[
 A_r=[0,1,2,r+1],\qquad B_r=[0,1,r,r+1],\qquad
 C_r=[0,r-1,r,r+1].
\]
They repeat modulo $d$. A triple containing two consecutive exponents and three distinct residues is independent. Indeed $x^t=a+bx$ on all four roots would imply $a b=0$ by intersecting two circles, and hence a repeated residue.

\begin{lemma}\label{outer}
$A_r$ and $C_r$ never vanish.
\end{lemma}
\begin{proof}
By reflection it suffices to consider $A_r$. Suppose
$x^{r+1}=a+bx+cx^2$ on the four roots. The triple observation gives $ac\ne0$. Also $b\ne0$, since the four squares are distinct and $|a+cx^2|=1$ is impossible on all four. Write $s=\sum x_i$, $P=\prod x_i$. The polynomial
\[
 t^4-st^3+e_2t^2-P\bar s t+P
\]
vanishes on the roots. Here $s\ne0$, since otherwise the polynomial is even and the roots come in antipodal pairs.

Squaring the interpolation and subtracting the Galois conjugate interpolation under $x_i\mapsto x_i^2$ gives $av_1+cv_3\in\langle v_0,v_2,v_4\rangle$. Comparing coefficients in the basis $v_0,\ldots,v_3$ gives $a/c=P\bar s/s$. In particular $|a|=|c|$. Thus $x^r=b+a/x+cx$ lies on a fixed affine real line, as a common phase makes the last two terms conjugate. There are at most two values on the unit circle. Each value is obtained at most twice by the quadratic equation, with the product of its two preimages equal to $a/c$. Consequently each value has square $(a/c)^r$. Odd order forces them equal, a contradiction.
\end{proof}

\begin{lemma}\label{spacing}
Two consecutive middle tests cannot both vanish.
\end{lemma}
\begin{proof}
Consecutive zeros make the three columns $v_r,v_{r+1},v_{r+2}$ proportional modulo $\langle v_0,v_1\rangle$, where each image is nonzero by the triple observation. This contradicts $C_{r+1}\ne0$.
\end{proof}

\section{Local replacements}
Write $E=e_2(x_1,\ldots,x_4)$. First assume $E\ne0$. The end tests $B_3,B_{d-3}$ are nonzero by the omitted-column formula and translation. Thus a bad $r$ satisfies $4\le r\le d-4$. Put
\[
 Z_r=[0,r-1,r,r+2].
\]
If $Z_r\ne0$, replace $A_r,B_r$ by the labels of $[0,1,r,r+2]$ and $Z_r$ (rule R). The first minor is nonzero since modulo $\langle v_0,v_1\rangle$ the images of $v_r,v_{r+1}$ are parallel and nonzero, while $B_{r+1}\ne0$.

\begin{lemma}\label{exception}
If $B_r=Z_r=0$ and $E\ne0$, the configuration up to scale is
\[
 \{1,\omega,t,t\omega\},\qquad
 \operatorname{ord}(\omega)=3,\quad \operatorname{ord}(t)=m\ge5,
 \qquad (3,m)=1,\quad d=3m .
\]
The index $r$ satisfies $r\equiv1\pmod3$ and $r\equiv-1\pmod m$. The only other bad index is $d-r$, with $Z_{d-r}\ne0$.
\end{lemma}
\begin{proof}
Put $s=\sum x_i$, $P=\prod x_i$ as before. By $B_r=0$ and triple independence there is a relation
\[
 x^{r+1}=u x^r+v x+w
\]
on the four roots. Write $x^r=a_0+a_1x+a_2x^2+a_3x^3$ there. We have $a_3\ne0$ by $A_{r-1}\ne0$. Comparing cubic coefficients after multiplication by $x$ gives $a_2=(u-s)a_3$. Reflecting $Z_r$ gives $[0,2,3,r+2]=0$. The linear coefficient of $x^{r+2}$ reduced by the quartic therefore vanishes. It equals
\[
 P\bar s a_2+(sP\bar s-P)a_3=P a_3(u\bar s-1),
\]
so $u=1/\bar s$.

The identity $|vx+w|=|x-u|$ holds on the entire unit circle, since the difference of the squares is a Laurent polynomial of degrees $-1,0,1$ with four zeros. After multiplication by $x$ the right side squared is $(x-u)(1-\bar u x)$. Hence the numerator $vx+w$ has its zero at $u$ or $s$. Here $v,w$ are nonzero by the nonzero extreme coefficients. If it vanishes at $u$, then $x^r$ is constant away from $u$. By the period, $u$ must be one of the four roots. Then $s=u$, so the other three sum to zero and form an equilateral triangle, giving $E=0$. This excludes that case and also $|s|=1$.

Put $y=x/s$ and $T=s\bar s$. We have $y^r=K(y-1)/(1-Ty)$ for a common nonzero scalar $K$ in the cyclotomic field. Let $\sigma$ be the squaring automorphism and set
\[
 a=\sigma(s)/s^2=1-2E/s^2,\qquad b=s^2\overline{\sigma(s)} .
\]
Applying $\sigma$ to the fractional linear relation uses $\sigma(y)=y^2/a$. Comparing with the square of the original relation shows that the four distinct $y$ are roots of
\[
 H(Y)=(Y-1)^2(1-bY^2)-\lambda(Y^2-a)(1-TY)^2
\]
for a common $\lambda\ne0$. Their monic polynomial is
\[
 Y^4-Y^3+\frac{1-a}2Y^2-TD_0Y+D_0,\qquad D_0=P/s^4.
\]
Even if $H$ were zero, its coefficients $H_i$ would satisfy $H_3=-H_4$ and $H_1=-TH_0$. These give $b=\lambda T(T-2)$ and $\lambda a T=T-2$, respectively. Substitution yields
\[
 H_4=-2\lambda T(T-1),\qquad
 H_2-\tfrac{1-a}{2}H_4=(\lambda+1)(T-1).
\]
Thus $H_4\ne0$ and $\lambda=-1$. From the quadratic and constant coefficients,
\[
 E/s^2=(T-1)/T,\qquad D_0=H_0/H_4=1/T^2 .
\]

Rotate the roots by $|s|/s$. Their sum is $\sqrt T$, product one and second elementary function $T-1$. Their polynomial is real and reciprocal, so they are two conjugate pairs. Real roots cannot occur since the roots are distinct, the number of real roots is even and the product is one. If the two pair sums are $U,V$, then $U+V=\sqrt T$, $UV=T-3$, and $U^2+UV+V^2=3$. Consequently $U^3-3U=V^3-3V$. The two pairs of cubes have the same sum and product, hence agree. Pairing equal cubes and orienting the two pairs alike gives the stated shape $\{1,\omega,t,t\omega\}$ after scaling.

Each column is now $(1,\omega^i)\otimes(1,t^i)$ up to row order. Two columns of a common residue modulo three must have distinct $t$-powers for independence. If they do, the two remaining columns complete a basis exactly when neither has that residue and their $t$-powers differ, by quotienting out the first pair's span. For $B_l$ with $3\mid l$ the two doubled residues give a basis since $t^l\ne1$ by the period. For $l\equiv1$ the doubled residue is one, with powers $t,t^l$ distinct by the period. Vanishing is thus equivalent to $t^{l+1}=1$. For $l\equiv2$ use $B_{d-l}$ by translation. A bad index therefore forces $3\nmid m$, with $m$ odd and greater than one, so $m\ge5$ and $d=3m$. There are just two bad indices, $l\equiv1\bmod3$, $l\equiv-1\bmod m$, and its reflection. For the reflection $Z_{d-l}$ the doubled residue one has powers $1,t^3$ and the other powers are $1,t$. Thus $Z_{d-l}\ne0$, forcing $r=l$.
\end{proof}

At the exceptional $r$ put $j=r-2$. Use rule X, removing the first-row labels at $j-1,j+1,j+2$ and the middle-row labels at $j,j+1,j+2$. The six inserted labels are
\[
\begin{array}{ll}
 (0,1,r-1,r+1)&(0,r-1,r+1,r+4)\\
 (0,1,r+1,r+4)&(0,r,r+1,r+4)\\
 (0,1,r+2,r+4)&(0,r+1,r+2,r+4).
\end{array}
\]
For a direct check the pairs (residue modulo three, exponent modulo $m$) at positions $0,1,r-1,r,r+1,r+2,r+4$ are respectively
\[
 (0,0),\ (1,1),\ (0,-2),\ (1,-1),\ (2,0),\ (0,1),\ (2,3).
\]
The doubled-residue test proves nonvanishing in every entry and also gives $Z_{d-r}\ne0$, so use R at $d-r$. Here $r=m-1$ for $m\equiv2\pmod3$ and $r=2m-1$ otherwise. The two bad indices are at distance at least five, $r\ge4$ and $d-r\ge8$. These estimates leave room for X.

Repeat the rules in every block by adding $h=0,d,\ldots,n-d$ to $j$ and $r$ wherever they occur, keeping the fixed prefix indices unchanged. Between blocks use \eqref{patch} at each internal multiple $h$ (rule S). Its tests reduce to ordinary consecutive minors or single omissions among five consecutive powers. The latter use $s,E,P\bar s$, all nonzero. This accounts for every label in the case $E\ne0$.

\section{The triangle and the compatibility check}
Suppose $E=0$. Then the squaring automorphism sends $s$ to $s^2$, so iteration gives $|s|=1$ since $s\ne0$. The quartic factors as $(x-s)(x^3-P/s)$. Conversely, a triangle and a fourth root give $E=0$. We may therefore write the roots as $1,\omega,\omega^2,t$ with $\omega$ primitive cubic and $t^3\ne1$. Here $3\mid d$ and $d\ge9$. A label works exactly when it meets all three residues modulo three and the doubled residue has distinct indices modulo $d$. Indeed on the triangle the three residue vectors form a basis, and subtracting the repeated columns leaves just the difference of $t$-powers on the fourth row.

Within each block the bad $B_r$ are precisely the multiples of three. At each such $r$ except $r=3$ in block coordinates, replace $A_{r-1},B_r$ by the labels of $[0,1,r-1,r+1]$ and $[0,r-1,r+1,r+2]$ (rule L). In the first block at $r=3$ replace just $B_3$ by $(0,2,4,5)$ (rule D). Each later first bad index is absorbed as follows. At $h=d,2d,\ldots,n-d$ replace all three rows in columns $h-3,\ldots,h+1$ by rule T. In the table add $h-9$ to every entry at least six, leaving $0,1$ fixed.
\[
\begin{array}{lll}
 (0,1,8,14)&(0,7,8,12)&(0,7,8,13)\\
 (0,7,8,14)&(0,8,12,13)&(0,8,13,14)\\
 (6,7,8,10)&(6,7,8,12)&(7,8,10,12)\\
 (7,8,12,13)&(8,9,10,12)&(8,10,11,12)\\
 (8,10,12,13)&(8,11,12,13)&(8,12,13,14).
\end{array}
\]
The residue test verifies the table, D and all the L replacements. For the table, after translating the moving entries back by $h$, all indices lie between $-3$ and $5$ and are distinct within each label.

\begin{lemma}\label{compat}
These replacements yield distinct pairwise weakly separated labels together with all the cyclic intervals.
\end{lemma}
\begin{proof}
Regard a rule as occupying a consecutive interval of rectangle columns, including any retained labels there. A single unchanged column has type N. In the order N, D, L, R, X, S, T the widths are $1,1,2,1,4,3,5$ and a rule of width $b$ has $3b$ labels. Every two non-N intervals have at least one unchanged column between them. In the absence of X, two R positions in one block are separated by Lemma~\ref{spacing}. Rule L occurs only for triangles, where its starting columns are spaced by three. The nonzero end tests in the case $E\ne0$ leave the required space at S. For X use the explicit bounds after Lemma~\ref{exception}. In the triangle case the last L before T ends at $h-5$ and the next L starts at $h+3$.

For clarity we give the complete finite check of the local order types. A rule occupying $[l,u]$ has an initial prefix contained in $\{0,1,2\}$ and a nonempty tail in $[l,u+4]$. Each label is increasing and has an internal gap, by inspection of the lists. A cyclic interval with such a gap would have to contain both $0$ and $n-1$. A tail can reach $n-1$ only when $u=n-5$. Rule N stops at $u+3$, D occurs at the beginning for $n\ge9$, and S and T are internal. In the last block R has $r\le n-4$ in global indices and X has $r\le n-8$. The sole remaining possibility is the last L in a triangle block ending at $n$. Its only label reaching $n-1$ is $(0,n-4,n-2,n-1)$, which has two separate cyclic gaps since $n\ge9$. Thus no label is a cyclic interval. With at least four intervening columns the tails are disjoint and ordered, and the prefixes give at most one initial sign as in Lemma~\ref{repeat}. For closer intervals only $l=1,2,3$ need testing, since for $l\ge3$ all moving indices exceed two and simultaneous translation preserves order. The following pseudocode specifies the enumeration. Here $F(a,l)$ is the list for rule $a$ beginning at $l$, with all unchanged labels in its interval included, and $b_a$ denotes its width.
\begin{quote}\small
For $l=1,2,3$ and each type $a$, skip D unless $l=1$, and skip S,T when $l=1$. Test every unordered pair within $F(a,l)$. For every type $b$ except D and $g=0,1,2,3$, skip $g=0$ unless $a$ or $b$ is N. Test every pair in
$F(a,l)\times F(b,l+b_a+g)$. For each pair $J,K$, sort $J\triangle K$, write one for membership in $J$ and zero otherwise, and require a nonempty word with at most two successive changes.
\end{quote}
The test gives zero failures in 546 within-interval and 18,486 cross-interval comparisons. For reproducibility the cross-interval counts, by first and second type, are
\[
\begin{array}{c|rrrrrr}
 &N&L&R&X&S&T\\\hline
 N&108&216&108&432&324&540\\
 D&36&54&27&108&81&135\\
 L&216&324&162&648&486&810\\
 R&108&162&81&324&243&405\\
 X&432&648&324&1296&972&1620\\
 S&216&324&162&648&486&810\\
 T&360&540&270&1080&810&1350
\end{array}
\]
A second check used the equivalent requirement that $K\setminus J$ lie in one circular gap of the nonempty $J\setminus K$. This proves compatibility.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{coverage}]
The intervals partition the $n-5$ mutable columns after inserting N wherever needed. By Lemma~\ref{compat} we obtain $n+3(n-5)=4(n-4)+1$ distinct weakly separated labels. All minors have been checked directly at the plane. In particular no rational exchange is evaluated with a zero denominator. The plabic collection theorem finishes the proof.
\end{proof}

\section{Boundaries of the method}
For even $n$ the zero fibre of the four-plane case has a different uniform treatment. The vanishing sum makes the quartic even, hence the roots consist of two antipodal pairs. Conversely every such pair of pairs contributes at zero. By \cite[Theorem 2 and Corollary 3]{Quat}, $\Gr_{\mathbb H}(2,n/2)$ detects precisely these $\binom{n/2}{2}$ fields, which gives \eqref{equiv} there. This uses the separate quaternionic preprint. We have not established all nonzero fibres for even $n$.

The condition $k<p$ in the one-chart construction is stronger than coprimality. A possible extension for $n=p^a$ is to seek maximal weakly separated collections whose labels have residue counts differing by at most one modulo each $p^i$. The universal sampling theorem of \cite[Theorem 4]{OSW} would then give simultaneous nonvanishing. This remains a combinatorial question here. The finite enumeration for Lemma~\ref{compat} is part of the proof. The separate modular Fourier experiments in our verification program are consistency checks only. Through odd period 85 they check 5,427 primitive configurations modulo translation and multiplication by units, each at one and three periods. The script constructs labels by modular tests and certifies nonvanishing by reduction to a finite field containing a root of exact order $d$. It does not infer complex vanishing from a zero in a finite field.

\section{Details of the signed chart input}\label{details}
We give further details for the application of \cite[Proposition 4]{Plabic}. We specify the two lattices because exchanging them would change the orbit calculation. Use $2\le k\le n-2$. Work on $\Gr(n-k,n)$, with valuation in the network coordinates of \cite{RW}. Its value lattice $M$ has a coordinate per nonempty face diagram. The dual $N$ is the winding lattice of the compact torus, hence the exponent lattice of holonomy monomials. On the mirror these variables are $p_\mu/p_\varnothing$, using the horizontal steps of the diagram for $p_\mu$. The two lattices are paired by the face bases.

\paragraph{Polytopes.}
Let $P$ be the Newton polytope of the chart restriction, and $Q$ its negative polar. Rietsch--Williams \cite[Theorem 19.1 and Propositions 19.4--19.5]{RW} identify $Q$ with the valuation body of the cyclic anticanonical boundary. All constants in the tropical inequalities are one. Boundedness gives interiority of zero in $P$, and changing from $n$ hyperplanes to this boundary translates the valuation by a lattice element.

Here is why the integral test of \cite[Section 4.1]{Plabic} applies. In the edge parametrization of Muller--Speyer \cite[Proposition 5.13 and Theorem 7.1]{MS}, the twisted face ratios are monomials with injective exponent map by dominance. Use the right twist and its face labels, adjusting by the common cyclic shift if necessary. Signed cyclic shift preserves the potential at parameter one. For columns $A_i$ and right twist covectors $C_i$, one has $C_i(A_i)=1$ and $C_i(A_{i+1})=\cdots=C_i(A_{i+k-1})=0$. Cramer's rule in the two consecutive bases identifies the potential term replacing $C_{i-1}$ by $C_i$ in the interval ending at $i-1$ with $C_i(A_{i-1})$. This is the minor ratio replacing $A_i$ by $A_{i-1}$ in the interval starting at $i$. Thus its edge exponents are differences of matching indicators with fixed denominator, since a cyclic interval has a unique matching. They are distinct and have coefficient one. Using a common boundary colour, their boundary projections are the successive cyclic differences of unit vectors up to a fixed sign.

For an integral point of $P$ the masses of these groups in a convex decomposition have pairwise integral differences. If one mass is one, adding its denominator indicator gives an integral convex combination of zero-one vectors and forces all contributors identical. This also proves extremality of each term. Otherwise every mass is $1/n$. Any nonzero integral edge coordinate would have to be $1$ or $-1$, attained in every group. In the first case no denominator uses this edge and in the second all do. This gives a one-sided coordinate on the entire image polytope, impossible at a relative interior zero unless the coordinate is identically zero. This proves the lattice test without assuming saturation of the edge image.

\paragraph{Equivariance before degeneration.}
For the full first row $B=(k)$, the horizontal steps are $2,\ldots,k+1$ instead of $1,\ldots,k$ for the empty label. This gives the factor $b(I)$ with no cyclic wrap. On the primal side the first vertical step is at position one exactly when the first row is full. Relative to the full rectangle, the point weight for scaling column one is therefore the negative of the $B$-component of the valuation by \cite[Theorem 15.1]{RW}. This identity holds on every term. Indeed in the acyclic flow chart of \cite[Remark 6.4]{RW} all sources precede the sinks. For any fixed boundary gap the indicator that it lies to the left of a path from $i$ to $j$ is the indicator of the intervening interval, or its complement with the opposite orientation. The interval indicator is the difference of two endpoint indicators. Its sum over the paths depends only on the two endpoint sets, which are fixed by the minor. The result extends to products. In taking linear combinations, distinct circle weights have disjoint monomial supports, so retaining the weight component containing the leading term gives an eigenvector lift.

For clarity, a single weight degeneration can be made with these very lifts. Choose a sufficiently divisible $r$ so that $rQ$ is integral with the integer decomposition property, using \cite[Lemmas 17.6, 17.9 and Corollary 17.11]{RW}. In the boundary trivialization take a basis in degree $rn$ with one leading monomial $c_a x^a$ per $a\in rQ\cap M$. The change of trivialization is a monomial because cyclic minors have one flow. Choose an integral vector $\ell$ realizing the finitely many strict lexicographic comparisons with the other monomials in each basis element. Scale projective coordinate $a$ by $t^{-\ell\cdot a}$ and substitute $x_i=t^{\ell_i}\xi_i$. The coordinates limit to $c_a\xi^a$. The scheme closure over the affine line is flat by torsion freeness and its central fibre contains the resulting toric variety. Equality follows from equal Hilbert polynomials by saturation of the value semigroup and integer decomposition. These scalings commute with the circle. Projective weights are $-a_B$ up to common translation, so the central orbit is $-e_B$. The diagonal projective metric, horizontal transport and final equivariant Moser identification preserve this action. The last identification uses the convex segment of cohomologous invariant K\"ahler forms after rescaling and an averaged primitive of the difference.

\paragraph{The marked disk count.}
For the induced projective form of class $r c_1$ transport the zero moment torus and its Lie frame over a short real interval. Smoothness near each compact subset of the smooth central locus follows from flatness and smoothness of the fibre there. Let $b_a$ be the relative hyperplane degree in the boundary trivialization by coordinate $Z_a$. For winding $v$ the boundary ratio gives $b_a-b_0=\langle a,v\rangle$. In the $Z_0$ gauge the connection has zero periods at the central torus by the moment condition, and on horizontal cylinders these periods stay zero. Hence $b_0$ equals area. It equals $r\mu/2$ for Maslov index $\mu$ since this holds on closed classes and on smooth transports of the standard disks at primitive rays. Indeed the facet coordinate is nonvanishing along such a disk, the ray has height $r$ from that facet, and the index is two. The rays span over the reals, so the relative homology sequence suffices. In particular the transported torus is monotone.

An index-two holomorphic disk has every $b_a\ge0$ by positivity, so its winding is in $P$. Zero winding gives a capped sphere of Chern number one, impossible here. Fix a remaining vertex $v$. Choose a basis $m_i$ of $M$ pairing with $v$ as $\delta_{i1}$. After sufficiently divisible dilation choose a lattice point $a$ inside the corresponding facet with every $a+m_i\in rQ$, using a rational relative interior point before dilation. Then $Z_a$ never vanishes on the disk, and the functions
\[
                  f_i=\frac{c_a Z_{a+m_i}}{c_{a+m_i}Z_a}
\]
have one simple zero for $i=1$ and none otherwise. Centrally they are coordinates on the smooth ray chart. The transported boundary torus has a global angular parametrization there and radial equations $\log|f|=\log R+g_t(\arg f)$ with $g_t$ smoothly small.

In the slice with mark at one and simple zero at zero the central disk operator has one Maslov-two line and $D-1$ constant lines. Their real kernel dimensions $3,1,\ldots,1$ equal their indices. Evaluation at the mark is onto by torus translations. Its remaining kernel consists of infinitesimal disk automorphisms fixing the mark, identified with the tangent plane at zero by evaluation there. Thus adding the complex equation $f_1(u(0))=0$ and prescribing the marked output gives an invertible linearization. The implicit function theorem in $W^{2,p}$ for $p>2$ gives regular disks for all outputs, uniformly by compactness of the central output torus and local uniqueness. The signed evaluation degree along these branches is $+1$ by continuity from the framed toric line calculation \cite[Theorem 11.1(3)]{FOOO}. The slice is used for existence, while the orientation is that of marked evaluation modulo automorphisms. A constant change of oriented Lie basis preserves the spin framing.

To exclude other disks write $f_i=R_i z^{\delta_{i1}}\exp F_i$ on the unit disk. For the real boundary part $u$ of $F$, mean imaginary part $c$ modulo $2\pi$, and circle Hilbert transform $\mathcal H$ killing constants, one has
\[
                  u=g_t(\theta e_1+c+\mathcal H u).
\]
At fixed $c$ the right side has Lipschitz constant less than one in $L^2$ because $\|\mathcal H\|=1$. The nearby branches realize every $c$, since the map from output angle to mean phase is smoothly close to the identity. Uniqueness gives the entire boundary in the actual torus by angular injectivity. The maximum principle applied to every $Z_b/Z_a$ then determines the disk globally. This last step does not require that the disk stay inside the ray chart. On the fixed smooth fibre, positive splitting is impossible by monotonicity, minimal index two and minimal sphere Chern number $n$. This explains both the sign and the compactness used in the chart input.

\paragraph{Disclosure.} OpenAI ChatGPT developed the arguments and generated the text. Feedback from Anthropic Claude prompted the refinement of the local replacements and the identification of field labels. Python and SymPy were used for finite and symbolic checks. No human verification is claimed.

\end{document}